\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{AVL Balanced Binary Search Trees in Lean~4: Exact Fibonacci Bounds, Four-Case Rotations, and Verified Dynamic Updates}
\author{Contributed by Jaden Wong}
\date{December 27, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{AVLTrees.lean}, namespace \texttt{AVLTrees}, 2{,}048 lines, 88{,}209 bytes) of AVL balanced binary search trees (Adelson-Velsky and Landis, 1962). Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{admit}, no \texttt{axiom}, no \texttt{native\_decide}, and no \texttt{unsafe}---we machine-check: (i)~a polymorphic strict total key order class (\texttt{KeyOrder}) with three-way comparison instantiated for both $\mathbb{N}$ and $\mathbb{Z}$, together with height-cached binary trees (\texttt{Tree}) and exact \texttt{BST}, \texttt{Balanced} ($|h(l) - h(r)| \le 1$, equivalently $|\mathrm{balanceFactor}(t)| \le 1$), \texttt{HeightCached}, and combined \texttt{IsAVL} invariants; (ii)~the exact Fibonacci minimum-size lower bound $F_{h+2} - 1 \le \mathrm{size}(t)$ (equivalently $F_{h+2} \le \mathrm{size}(t) + 1$), its tightness via canonical minimal AVL trees (\texttt{fibTree}) of exact height $h$ and size $F_{h+2} - 1$, the exponential upper envelope $\mathrm{size}(t) + 1 \le 2^h$, and the pure-integer rational height bound $(8/5)^h \le \mathrm{size}(t) + 1$ (since $8/5 = 1.6 < \varphi$); (iii)~all four rotations (\texttt{rotRight}/LL, \texttt{rotLeft}/RR, \texttt{rotLR}/LR, \texttt{rotRL}/RL), including double-rotation decomposition identities, exact in-order traversal preservation, membership and size preservation, BST ordering preservation, height-cache preservation, and balance restoration via \texttt{balance}; (iv)~verified lookup (\texttt{contains}), insertion (\texttt{insert}), minimum extraction (\texttt{extractMin}), and deletion (\texttt{delete}) satisfying \texttt{IsAVL}, exact membership specifications ($\mathrm{mem}\,k\,(\mathrm{insert}\,x\,t) \iff k = x \lor \mathrm{mem}\,k\,t$ and $\mathrm{mem}\,k\,(\mathrm{delete}\,x\,t) \iff k \ne x \land \mathrm{mem}\,k\,t$), and exact size specifications; and (v)~computable boolean checkers (\texttt{checkAVL}) together with kernel-verified concrete witnesses exercising all four rotations, a 10-element build followed by 4 deletions, and minimal Fibonacci AVL trees of heights $0$ through $5$. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (18 using \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; 6 using \texttt{propext} and \texttt{Classical.choice}; 3 using \texttt{propext}; and 3 using no axioms at all).
\end{abstract}


\section{Introduction}
Adelson-Velsky and Landis \cite{avl1962} introduced the first self-balancing binary search tree data structure, maintaining the height-balance invariant $|h(l) - h(r)| \le 1$ at every internal node via four local pointer rotations (LL, RR, LR, and RL). That invariant forces every AVL tree of height $h$ to contain at least $F_{h+2} - 1$ nodes, guaranteeing $O(\log n)$ height and hence logarithmic worst-case cost for search, insertion, and deletion \cite{knuth1998}.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{AVLTrees.lean}, namespace \texttt{AVLTrees}). Every definition, invariant, rotation identity, bound, and dynamic-update specification is checked directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{admit}, no \texttt{axiom}, no \texttt{native\_decide}, and no \texttt{unsafe}. The full verification transcript and \texttt{\#print axioms} audit of 30 key declarations are recorded verbatim in \texttt{anc/verification.log}.

\section{Key Orders, Height-Cached Trees, and Invariants}
\label{sec:model}

\begin{definition}[Strict Total Key Order, \texttt{KeyOrder}]
A type $\alpha$ carries a \texttt{KeyOrder} instance if it provides a strict order relation $\mathrm{lt} : \alpha \to \alpha \to \mathrm{Prop}$ and a computable three-way comparator $\mathrm{cmp} : \alpha \to \alpha \to \mathrm{Ordering}$ such that:
\begin{enumerate}
\item $\mathrm{cmp}\,a\,b = \mathrm{lt} \iff \mathrm{lt}\,a\,b$, \quad $\mathrm{cmp}\,a\,b = \mathrm{eq} \iff a = b$, \quad $\mathrm{cmp}\,a\,b = \mathrm{gt} \iff \mathrm{lt}\,b\,a$;
\item $\neg\,\mathrm{lt}\,a\,a$ (irreflexivity) and $\mathrm{lt}\,a\,b \land \mathrm{lt}\,b\,c \implies \mathrm{lt}\,a\,c$ (transitivity).
\end{enumerate}
\end{definition}

From these axioms we prove asymmetry (\texttt{lt\_asym}), inequality from strict comparison (\texttt{ne\_of\_lt}, \texttt{ne\_of\_gt}), trichotomy (\texttt{trichotomy}), reflexivity (\texttt{cmp\_refl}), and swap symmetry (\texttt{cmp\_swap}), with the latter two constructive proofs depending on no axioms at all. Concrete instances are provided for $\mathbb{N}$ (\texttt{instKeyOrderNat} via \texttt{natCmp}) and $\mathbb{Z}$ (\texttt{instKeyOrderInt} via \texttt{intCmp}).

\begin{definition}[Height-Cached Binary Trees and Structural Measures]
A tree $t : \mathrm{Tree}\,\alpha$ is either $\mathrm{empty}$ or $\mathrm{node}\,h\,l\,k\,r$ storing a cached height $h \in \mathbb{N}$, left and right subtrees $l, r$, and key $k \in \alpha$. We define:
\begin{itemize}
\item \texttt{cachedHeight}: returns $0$ on $\mathrm{empty}$ and $h$ on $\mathrm{node}\,h\,l\,k\,r$ in $O(1)$ time.
\item \texttt{mkNode l k r}: constructs $\mathrm{node}\,(1 + \max(\mathrm{cachedHeight}\,l, \mathrm{cachedHeight}\,r))\,l\,k\,r$.
\item \texttt{height}, \texttt{size}: true structural height ($0$ for $\mathrm{empty}$, $1 + \max(h(l), h(r))$ for nodes) and node count ($0$ for $\mathrm{empty}$, $1 + \mathrm{size}(l) + \mathrm{size}(r)$ for nodes).
\item \texttt{balanceFactor}: signed integer difference $(h(l) : \mathbb{Z}) - (h(r) : \mathbb{Z})$ ($0$ on $\mathrm{empty}$).
\item \texttt{mem x t}: inductive set membership, satisfied iff $t = \mathrm{node}\,h\,l\,k\,r$ and $x = k \lor \mathrm{mem}\,x\,l \lor \mathrm{mem}\,x\,r$.
\item \texttt{toList t}: in-order traversal $\mathrm{toList}\,l \mathbin{+\!\!+} k :: \mathrm{toList}\,r$.
\end{itemize}
\end{definition}

Three inductive invariants combine into \texttt{IsAVL t}:
\begin{enumerate}
\item \emph{Height caching} (\texttt{HeightCached t}): every node stores $h = 1 + \max(\mathrm{height}\,l, \mathrm{height}\,r)$. We prove \texttt{cachedHeight\_eq\_height} (no axioms) and preservation under \texttt{mkNode}.
\item \emph{BST ordering} (\texttt{BST t}): at every node, every key in $l$ satisfies $\mathrm{lt}\,x\,k$ and every key in $r$ satisfies $\mathrm{lt}\,k\,x$. We prove \texttt{mem\_toList\_iff}, \texttt{length\_toList}, and \texttt{toList\_strictlySorted}: the in-order traversal of any BST is strictly sorted under \texttt{KeyOrder.lt}.
\item \emph{AVL balance} (\texttt{Balanced t}): at every node, $h(l) \le h(r) + 1$ and $h(r) \le h(l) + 1$. We prove \texttt{Balanced.bf\_bounds} ($-1 \le \mathrm{balanceFactor}\,t \le 1$) and the exact equivalence \texttt{balanced\_iff\_bf} relating \texttt{Balanced} to $|\mathrm{balanceFactor}\,t| \le 1$ at every node.
\end{enumerate}

We also verify the basic structural bounds \texttt{height\_le\_size} ($h(t) \le \mathrm{size}(t)$) and \texttt{size\_le\_pow\_two\_height} ($\mathrm{size}(t) + 1 \le 2^{h(t)}$).

\section{Exact Fibonacci Minimum-Size Lower Bound and Height Bound}
\label{sec:fib}

Define the standard Fibonacci sequence by $F_0 = 0$, $F_1 = 1$, and $F_{n+2} = F_{n+1} + F_n$ (\texttt{fib}). We verify positivity (\texttt{fib\_pos}: $0 < n \implies 0 < F_n$) and monotonicity (\texttt{fib\_mono\_step}, \texttt{fib\_mono}).

\begin{theorem}[Exact Fibonacci Lower Bound and Size Envelope]
For every balanced tree $t : \mathrm{Tree}\,\alpha$ of height $h = \mathrm{height}\,t$:
\begin{enumerate}
\item (\texttt{avl\_fib\_size\_succ\_bound}) $F_{h+2} \le \mathrm{size}(t) + 1$.
\item (\texttt{avl\_fib\_size\_bound}) $F_{h+2} - 1 \le \mathrm{size}(t)$.
\item (\texttt{avl\_size\_envelope}) $F_{h+2} \le \mathrm{size}(t) + 1 \le 2^h$.
\end{enumerate}
\end{theorem}
\begin{proof}
By structural induction on \texttt{Balanced t}. The empty tree satisfies $F_2 = 1 \le 0 + 1$. For a balanced node with subtrees $l, r$, assume without loss of generality $h(r) \le h(l)$ (the symmetric case is identical). Then $h = h(l) + 1$ and the balance invariant gives $h(l) \le h(r) + 1$, so monotonicity yields $F_{h(l)+1} \le F_{h(r)+2}$. Combining this with the inductive hypotheses $F_{h(l)+2} \le \mathrm{size}(l) + 1$ and $F_{h(r)+2} \le \mathrm{size}(r) + 1$ gives
\[
F_{h+2} = F_{h(l)+3} = F_{h(l)+2} + F_{h(l)+1} \le (\mathrm{size}(l) + 1) + (\mathrm{size}(r) + 1) = \mathrm{size}(t) + 1. \qedhere
\]
\end{proof}

To prove that the bound $F_{h+2} - 1$ is exact for every height $h \in \mathbb{N}$, we construct canonical minimal AVL trees $\mathrm{fibTreeFrom}\,lo\,h$ over $\mathbb{N}$ occupying the contiguous key interval $[lo, lo + F_{h+2} - 1)$, and set $\mathrm{fibTree}\,h = \mathrm{fibTreeFrom}\,0\,h$:
\begin{itemize}
\item $\mathrm{fibTreeFrom}\,lo\,0 = \mathrm{empty}$,
\item $\mathrm{fibTreeFrom}\,lo\,1 = \mathrm{mkNode}\,\mathrm{empty}\,lo\,\mathrm{empty}$,
\item $\mathrm{fibTreeFrom}\,lo\,(k + 2) = \mathrm{mkNode}\,l\,r_{\mathrm{key}}\,r$, where $l = \mathrm{fibTreeFrom}\,lo\,(k + 1)$, $r_{\mathrm{key}} = lo + (F_{k+3} - 1)$, and $r = \mathrm{fibTreeFrom}\,(r_{\mathrm{key}} + 1)\,k$.
\end{itemize}

\begin{theorem}[Tightness of the Fibonacci Bound, \texttt{fibTree\_tight}]
For every $h \in \mathbb{N}$, \texttt{fibTree h} satisfies $\mathrm{IsAVL}\,(\mathrm{fibTree}\,h)$, $\mathrm{height}\,(\mathrm{fibTree}\,h) = h$, and $\mathrm{size}\,(\mathrm{fibTree}\,h) = F_{h+2} - 1$.
\end{theorem}

To obtain a sharp logarithmic height bound in pure integer arithmetic (avoiding real logarithms or floating point), we observe that $8/5 = 1.6 < \varphi = (1 + \sqrt{5})/2 \approx 1.61803$ and prove:

\begin{theorem}[Rational Golden-Ratio Height Bound]
\begin{enumerate}
\item (\texttt{fib\_ge\_rational\_pow}) For all $n \in \mathbb{N}$, $8^n \le 5^n \cdot F_{n+2}$.
\item (\texttt{avl\_rational\_height\_bound}) For every balanced tree $t$ of height $h$, $8^h \le 5^h \cdot (\mathrm{size}(t) + 1)$, equivalently $h \le \log_{8/5}(\mathrm{size}(t) + 1) \approx 1.4748 \cdot \log_2(\mathrm{size}(t) + 1)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Base cases $n = 0$ ($1 \le 1$) and $n = 1$ ($8 \le 10$) hold by computation. For $n = k + 2$, using $64 \le 65 = 5 \cdot 8 + 25$ and both inductive hypotheses,
\[
8^{k+2} = 64 \cdot 8^k \le 5 \cdot 8^{k+1} + 25 \cdot 8^k
\le 5 \cdot 5^{k+1} F_{k+3} + 25 \cdot 5^k F_{k+2}
= 5^{k+2}(F_{k+3} + F_{k+2}) = 5^{k+2} F_{k+4}.
\]
Part~(2) follows immediately from \texttt{avl\_fib\_size\_succ\_bound}.
\end{proof}

\section{The Four AVL Rotations and Rebalancing}
\label{sec:rotations}

We define all four rotations explicitly using \texttt{mkNode} so cached heights are updated in $O(1)$ time:
\begin{itemize}
\item \emph{LL single right rotation} (\texttt{rotRight}): transforms $\mathrm{node}\,(\mathrm{node}\,a\,x\,b)\,y\,c$ into $\mathrm{mkNode}\,a\,x\,(\mathrm{mkNode}\,b\,y\,c)$.
\item \emph{RR single left rotation} (\texttt{rotLeft}): transforms $\mathrm{node}\,a\,x\,(\mathrm{node}\,b\,y\,c)$ into $\mathrm{mkNode}\,(\mathrm{mkNode}\,a\,x\,b)\,y\,c$.
\item \emph{LR double rotation} (\texttt{rotLR}): transforms $\mathrm{node}\,(\mathrm{node}\,a\,x\,(\mathrm{node}\,b\,y\,c))\,z\,d$ into $\mathrm{mkNode}\,(\mathrm{mkNode}\,a\,x\,b)\,y\,(\mathrm{mkNode}\,c\,z\,d)$.
\item \emph{RL double rotation} (\texttt{rotRL}): transforms $\mathrm{node}\,a\,x\,(\mathrm{node}\,(\mathrm{node}\,b\,y\,c)\,z\,d)$ into $\mathrm{mkNode}\,(\mathrm{mkNode}\,a\,x\,b)\,y\,(\mathrm{mkNode}\,c\,z\,d)$.
\end{itemize}
Each rotation acts as the identity on non-matching shapes. We prove exact structural decomposition identities (\texttt{rotLR\_eq\_comp} and \texttt{rotRL\_eq\_comp}) verifying that \texttt{rotLR} equals left rotation on the left child followed by right rotation at the root, and symmetrically for \texttt{rotRL}.

\begin{theorem}[Rotation Preservation Laws]
For every rotation $R \in \{\mathrm{rotRight}, \mathrm{rotLeft}, \mathrm{rotLR}, \mathrm{rotRL}\}$ and every tree $t : \mathrm{Tree}\,\alpha$:
\begin{enumerate}
\item $\mathrm{toList}\,(R\,t) = \mathrm{toList}\,t$ (\texttt{toList\_rot*});
\item $\mathrm{mem}\,w\,(R\,t) \iff \mathrm{mem}\,w\,t$ (\texttt{mem\_rot*});
\item $\mathrm{size}\,(R\,t) = \mathrm{size}\,t$ (\texttt{size\_rot*});
\item $\mathrm{HeightCached}\,t \implies \mathrm{HeightCached}\,(R\,t)$ (\texttt{cached\_rot*});
\item $\mathrm{BST}\,t \implies \mathrm{BST}\,(R\,t)$ (\texttt{bst\_rot*}).
\end{enumerate}
\end{theorem}

The smart rebalancing constructor \texttt{balance l k r} inspects \texttt{cachedHeight l} and \texttt{cachedHeight r} in $O(1)$ time and dispatches:
\begin{itemize}
\item if $h(l) > h(r) + 1$: \texttt{rotRight} (LL) when $h(ll) \ge h(lr)$, else \texttt{rotLR} (LR);
\item if $h(r) > h(l) + 1$: \texttt{rotLeft} (RR) when $h(rr) \ge h(rl)$, else \texttt{rotRL} (RL);
\item otherwise: \texttt{mkNode l k r}.
\end{itemize}
We prove \texttt{toList\_balance}, \texttt{mem\_balance}, \texttt{size\_balance}, \texttt{cached\_balance}, \texttt{bst\_balance}, and the central height/balance restoration lemma:

\begin{lemma}[Balance Restoration, \texttt{balance\_height\_balanced}]
Let $l, r$ be height-cached balanced trees satisfying $h(l) \le h(r) + 2$ and $h(r) \le h(l) + 2$, and let $b = \mathrm{balance}\,l\,k\,r$. Then:
\begin{enumerate}
\item \texttt{Balanced b};
\item $\max(h(l), h(r)) \le h(b) \le \max(h(l), h(r)) + 1$;
\item if $h(l) = h(r) + 2$ and $l = \mathrm{node}\,lh\,ll\,lk\,lr$ with $h(ll) \ne h(lr)$, then $h(b) = h(r) + 2$;
\item if $h(r) = h(l) + 2$ and $r = \mathrm{node}\,rh\,rl\,rk\,rr$ with $h(rl) \ne h(rr)$, then $h(b) = h(l) + 2$.
\end{enumerate}
\end{lemma}

\section{Verified Lookup, Insertion, and Deletion}
\label{sec:ops}

\paragraph{Lookup.}
The function \texttt{contains x t} performs standard binary search using \texttt{KeyOrder.cmp}. We prove \texttt{contains\_eq\_true\_iff}: for every BST $t$, $\mathrm{contains}\,x\,t = \mathrm{true} \iff \mathrm{mem}\,x\,t$ (depending only on \texttt{propext}).

\paragraph{Insertion.}
The function \texttt{insert x t} returns $\mathrm{mkNode}\,\mathrm{empty}\,x\,\mathrm{empty}$ on $\mathrm{empty}$, leaves the tree unchanged on $\mathrm{cmp}\,x\,k = \mathrm{eq}$, and recurses into the left or right subtree followed by \texttt{balance} otherwise.

\begin{theorem}[Correctness of AVL Insertion, \texttt{insert\_spec}, \texttt{insert\_mem\_iff}]
For every $x \in \alpha$ and every tree $t$ with $\mathrm{IsAVL}\,t$:
\begin{enumerate}
\item $\mathrm{IsAVL}\,(\mathrm{insert}\,x\,t)$;
\item $\forall k,\; \mathrm{mem}\,k\,(\mathrm{insert}\,x\,t) \iff k = x \lor \mathrm{mem}\,k\,t$;
\item $h(t) \le h(\mathrm{insert}\,x\,t) \le h(t) + 1$;
\item whenever $h(\mathrm{insert}\,x\,t) = h(t) + 1$ and $h(t) > 0$, the resulting root has unequal child heights $h(l') \ne h(r')$;
\item (\texttt{size\_insert\_of\_mem}, \texttt{size\_insert\_of\_not\_mem}) $\mathrm{size}\,(\mathrm{insert}\,x\,t) = \mathrm{size}(t)$ if $\mathrm{mem}\,x\,t$, and $\mathrm{size}(t) + 1$ otherwise.
\end{enumerate}
\end{theorem}
Condition~(4) is the key inductive invariant ensuring that whenever insertion grows a subtree to create a height difference of $2$, \texttt{balance} always strictly reduces height back to $h(t)$ via items~(3)--(4) of \texttt{balance\_height\_balanced}.

\paragraph{Minimum Extraction and Deletion.}
The helper \texttt{extractMin t} removes the minimum key of a nonempty tree and rebalances along the return path. In \texttt{extractMin\_spec} we verify that for any nonempty AVL tree $t$, \texttt{extractMin t} returns $\mathrm{some}\,(m, t')$ where $m$ is a minimum element of $t$, $\mathrm{IsAVL}\,t'$ holds, $\mathrm{mem}\,y\,t' \iff y \ne m \land \mathrm{mem}\,y\,t$, and $h(t) - 1 \le h(t') \le h(t)$.

The function \texttt{delete x t} recurses left or right followed by \texttt{balance}, and when $\mathrm{cmp}\,x\,k = \mathrm{eq}$ replaces the deleted key with the in-order successor returned by \texttt{extractMin r} (or returns $l$ if $r = \mathrm{empty}$), rebalancing via \texttt{balance}.

\begin{theorem}[Correctness of AVL Deletion, \texttt{delete\_spec}, \texttt{delete\_mem\_iff}]
For every $x \in \alpha$ and every tree $t$ with $\mathrm{IsAVL}\,t$:
\begin{enumerate}
\item $\mathrm{IsAVL}\,(\mathrm{delete}\,x\,t)$;
\item $\forall k,\; \mathrm{mem}\,k\,(\mathrm{delete}\,x\,t) \iff k \ne x \land \mathrm{mem}\,k\,t$;
\item $h(t) - 1 \le h(\mathrm{delete}\,x\,t) \le h(t)$;
\item (\texttt{size\_delete\_of\_mem}, \texttt{size\_delete\_of\_not\_mem}) $\mathrm{size}\,(\mathrm{delete}\,x\,t) + 1 = \mathrm{size}(t)$ if $\mathrm{mem}\,x\,t$, and $\mathrm{size}\,(\mathrm{delete}\,x\,t) = \mathrm{size}(t)$ otherwise.
\end{enumerate}
\end{theorem}

\section{Bulk Construction, Checkers, and Executable Witnesses}
\label{sec:witnesses}

We define \texttt{fromList xs} by left-folding \texttt{insert} over \texttt{empty}, proving \texttt{fromList\_isAVL} ($\mathrm{IsAVL}\,(\mathrm{fromList}\,xs)$) and \texttt{fromList\_mem\_iff} ($\mathrm{mem}\,k\,(\mathrm{fromList}\,xs) \iff k \in xs$). We also provide computable boolean checkers \texttt{checkBST}, \texttt{checkBalanced}, \texttt{checkCached}, and \texttt{checkAVL}.

All concrete witnesses below are proved purely by kernel reduction (\texttt{rfl}) without \texttt{native\_decide}:
\begin{itemize}
\item \emph{All four rotations} (\texttt{witness\_all\_four\_rotations}, \texttt{witness\_rotations\_canonical\_shape}): inserting $[30, 20, 10]$ (LL), $[10, 20, 30]$ (RR), $[30, 10, 20]$ (LR), and $[10, 30, 20]$ (RL) all yield the identical balanced tree with root $20$, in-order traversal $[10, 20, 30]$, height $2$, and $\mathrm{checkAVL} = \mathrm{true}$.
\item \emph{Insert and delete sequence} (\texttt{witness10\_spec}): building from $[50, 25, 75, 10, 30, 60, 80, 5, 15, 27]$ produces a valid AVL tree of size $10$ and height $4$; deleting $25, 80, 10, 50$ (exercising leaf, single-child, and root in-order successor deletion) produces a valid AVL tree of size $6$, height $3$, and in-order traversal $[5, 15, 27, 30, 60, 75]$ with $\mathrm{contains}\,50 = \mathrm{false}$ and $\mathrm{contains}\,27 = \mathrm{true}$.
\item \emph{Minimal Fibonacci trees} (\texttt{witness\_fib\_trees}): for heights $h = 0, 1, 2, 3, 4, 5$, \texttt{fibTree h} has $\mathrm{checkAVL} = \mathrm{true}$, height $h$, and exact minimal sizes $0, 1, 2, 4, 7, 12 = F_{h+2} - 1$.
\end{itemize}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{AVLTrees.lean} (2{,}048 lines, 88{,}209 bytes) were verified by Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero imports, zero \texttt{sorry}s, zero \texttt{admit}, zero \texttt{axiom}, zero \texttt{native\_decide}, and zero \texttt{unsafe}. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 18 depend on \texttt{[propext, Classical.choice, Quot.sound]}, 6 depend on \texttt{[propext, Classical.choice]}, 3 depend only on \texttt{[propext]}, and 3 depend on no axioms at all.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Order trichotomy & \texttt{KeyOrder.trichotomy} & (none) \\
Order swap symmetry & \texttt{KeyOrder.cmp\_swap} & (none) \\
Cache correctness & \texttt{cachedHeight\_eq\_height} & (none) \\
Balance-factor equivalence & \texttt{balanced\_iff\_bf} & \texttt{propext, Classical.choice, Quot.sound} \\
In-order membership & \texttt{mem\_toList\_iff} & \texttt{propext} \\
In-order strict sorting & \texttt{toList\_strictlySorted} & \texttt{propext} \\
Exponential upper bound & \texttt{size\_le\_pow\_two\_height} & \texttt{propext, Classical.choice, Quot.sound} \\
Fibonacci bound ($+1$ form) & \texttt{avl\_fib\_size\_succ\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Fibonacci bound ($-1$ form) & \texttt{avl\_fib\_size\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Two-sided size envelope & \texttt{avl\_size\_envelope} & \texttt{propext, Classical.choice, Quot.sound} \\
Rational bound $(8/5)^n \le F_{n+2}$ & \texttt{fib\_ge\_rational\_pow} & \texttt{propext, Classical.choice, Quot.sound} \\
Rational height bound & \texttt{avl\_rational\_height\_bound} & \texttt{propext, Classical.choice, Quot.sound} \\
Fibonacci tightness witness & \texttt{fibTree\_tight} & \texttt{propext, Classical.choice, Quot.sound} \\
LR composition identity & \texttt{rotLR\_eq\_comp} & \texttt{propext, Classical.choice} \\
RL composition identity & \texttt{rotRL\_eq\_comp} & \texttt{propext, Classical.choice} \\
LL rotation BST preservation & \texttt{bst\_rotRight} & \texttt{propext, Classical.choice} \\
RR rotation BST preservation & \texttt{bst\_rotLeft} & \texttt{propext, Classical.choice} \\
LR rotation BST preservation & \texttt{bst\_rotLR} & \texttt{propext, Classical.choice} \\
RL rotation BST preservation & \texttt{bst\_rotRL} & \texttt{propext, Classical.choice} \\
Balance restoration lemma & \texttt{balance\_height\_balanced} & \texttt{propext, Classical.choice, Quot.sound} \\
Lookup specification & \texttt{contains\_eq\_true\_iff} & \texttt{propext} \\
Insert full specification & \texttt{insert\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Insert membership spec & \texttt{insert\_mem\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Min extraction spec & \texttt{extractMin\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Delete full specification & \texttt{delete\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Delete membership spec & \texttt{delete\_mem\_iff} & \texttt{propext, Classical.choice, Quot.sound} \\
Bulk build AVL invariant & \texttt{fromList\_isAVL} & \texttt{propext, Classical.choice, Quot.sound} \\
Four-rotation witnesses & \texttt{witness\_all\_four\_rotations} & \texttt{propext, Classical.choice, Quot.sound} \\
10-insert / 4-delete witness & \texttt{witness10\_spec} & \texttt{propext, Classical.choice, Quot.sound} \\
Minimal Fibonacci witnesses & \texttt{witness\_fib\_trees} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{AVLTrees.lean} (namespace \texttt{AVLTrees}; verbatim transcript in \texttt{anc/verification.log}). Totals: 18 using \texttt{[propext, Classical.choice, Quot.sound]}, 6 using \texttt{[propext, Classical.choice]}, 3 using \texttt{[propext]}, 3 using no axioms, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}